\documentclass[10pt,letterpaper]{article}
\usepackage[hmargin=0.95in,vmargin=0.76in]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{xcolor}
\definecolor{ink}{RGB}{23,61,94}
\definecolor{soft}{RGB}{232,241,247}
\usepackage[colorlinks=true,urlcolor=blue,citecolor=blue]{hyperref}
\hypersetup{pdfauthor={Jonathan I. Meyer},pdftitle={Two qubits suffice for five indispensable Bell measurement settings}}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\vv}{\mathbf v}
\newcommand{\nn}{\mathbf n}
\newcommand{\sig}{\boldsymbol\sigma}

\begin{document}
\setlength{\abovedisplayskip}{7pt}
\setlength{\belowdisplayskip}{7pt}
\begin{center}
{\LARGE\bfseries Two qubits suffice for five indispensable\\[3pt] Bell measurement settings}\\[9pt]
{\large Jonathan I. Meyer}\\[2pt]
\textit{Independent Researcher}\enspace$\cdot$\enspace
{\small 29 December 2026}
\end{center}
\textbf{Abstract.}
Alice chooses between two three-outcome measurements and Bob among five binary measurements. We give a pure two-qubit state and fixed local POVMs whose correlations are nonlocal, although every restriction to four of Bob's settings is local. The minimum common local dimension is therefore two. A single $3\times3$ table and four updates certify all five restrictions. The Bell inequality violation is $87/3698$. For projective measurements the minimum common local dimension is three.

\section*{1.\quad From setting count to local dimension}
For one fixed pair of settings, a local model can simply sample both answers in advance. Bell showed that no single local model reproduces all quantum correlations across settings~\cite{bell}.

How many of Bob's settings can be indispensable? With $X$ Alice settings of $A$ outcomes each, every nonlocal nonsignalling behavior remains nonlocal on some subset of at most $K=A^X-X(A-1)$ Bob settings. Zambrini Cruzeiro and Gisin~\cite[Theorem~1]{z} proved this optimal nonsignalling bound. Here $K=3^2-2(3-1)=5$.

We seek correlations that are nonlocal on all five of Bob's binary settings but local on every restriction to four. Thus no Bell inequality lifted from four or fewer of Bob's settings can detect their nonlocality. Such a lifting simply gives zero weight to the additional settings~\cite{lift}.

Petkov~\cite[Remark~19]{p} leaves open whether the minimum local dimension for this property is two or three. Two qubits suffice.

\subsection*{The experiment}
Each run uses a fresh copy of the same entangled pair. Alice and Bob each choose one setting independently of the source and record one outcome. The branches in Figure~1 are alternatives.

\begin{center}
\setlength{\unitlength}{1pt}
\begin{picture}(430,158)
\color{ink}\sffamily\small
\put(215,142){\makebox(0,0){\bfseries Entangled qubit pair}}
\linethickness{0.65pt}
\put(169,133){\line(-3,-1){63}}\put(261,133){\line(3,-1){63}}
\put(106,102){\makebox(0,0){\bfseries Alice}}\put(324,102){\makebox(0,0){\bfseries Bob}}
\put(106,92){\line(-2,-1){44}}\put(106,92){\line(2,-1){44}}
\put(324,92){\line(-4,-1){88}}\put(324,92){\line(-2,-1){44}}
\put(324,92){\line(0,-1){22}}\put(324,92){\line(2,-1){44}}\put(324,92){\line(4,-1){88}}
\newcommand{\settingbox}[2]{\put(#1,57){\makebox(0,0){\colorbox{soft}{\makebox[26pt]{\strut $#2$}}}}}
\settingbox{62}{A_0}\settingbox{150}{A_1}
\settingbox{236}{B_0}\settingbox{280}{B_1}\settingbox{324}{B_2}\settingbox{368}{B_3}\settingbox{412}{B_4}
\put(106,30){\makebox(0,0){Setting $x\in\{0,1\}$}}
\put(324,30){\makebox(0,0){Setting $y\in\{0,1,2,3,4\}$}}
\put(106,12){\makebox(0,0){Outcome $a\in\{0,1,2\}$}}
\put(324,12){\makebox(0,0){Outcome $b\in\{0,1\}$}}
\end{picture}

{\small\textbf{Figure 1.} Each of the ten setting pairs admits six possible outcome pairs.}
\end{center}

The table contains 60 conditional probabilities $p(a,b\mid x,y)$. Locality requires a single distribution over predetermined answers that reproduces the statistics for all setting pairs. If we delete a setting of Bob's, the remaining eight setting pairs must admit such a distribution. We may use a different distribution for each deletion.

Let $d_A,d_B$ be the dimensions of the local Hilbert spaces. We minimize $\max(d_A,d_B)$ over states and fixed local measurements with this property, without extra shared randomness. Embedding the smaller space in the larger gives the same minimum as requiring equal dimensions~\cite{p}.
\newpage
\section*{2.\quad Constructing the two-qubit experiment}
Write $I$ for the qubit identity and $\sig=(\sigma_x,\sigma_y,\sigma_z)$ for the Pauli matrices. For each setting $x$ and outcome $a$, the left table gives the identity coefficient $t$ and Pauli coefficients $\vv=(v_1,v_2,v_3)$ of Bob's subnormalized conditional state $S_{a|x}$, up to a common scale. The right table gives the vector $\nn_y$ specifying Bob's two measurement effects $N_{b|y}$. Explicitly,
\[
 S_{a|x}=\frac{t I+\vv\cdot\sig}{86},\qquad
 N_{b|y}=\frac{43 I+(2b-1)\nn_y\cdot\sig}{86}.
\]
\[
\begin{array}{cc|r|rrr}
 x&a&t&v_1&v_2&v_3\\\hline
 0&0&20&-13&0&15\\0&1&11&4&0&-10\\0&2&12&11&0&3\\
 1&0&21&18&0&10\\1&1&11&-8&7&-1\\1&2&11&-8&-7&-1
\end{array}
\qquad\qquad
\begin{array}{c|rrr}
 y& n_{y,1}&n_{y,2}&n_{y,3}\\\hline
 0&0&0&43\\1&27&-23&-24\\2&27&23&-24\\3&36&-19&13\\4&36&19&13
\end{array}
\]
For either $x$, the three values of $t$ sum to 43. Since $\tr I=2$ and the Pauli matrices are traceless, the denominator $86=2\cdot43$ gives $\tr S_{a|x}=t/43$, Alice's outcome probability. Bob's normalized conditional state has Bloch vector $\vv/t$. Bob's measurement axis is parallel to $\nn_y$, with contrast $\|\nn_y\|/43$. The sign is negative for $b=0$ and positive for $b=1$.

The tabulated integers specify the example. Their scale is a convenient choice. For both settings the vectors sum to $(2,0,8)$, so averaging over Alice's outcome gives Bob the same state $T$ regardless of $x$.

All effects and conditional states are positive semidefinite since $t\ge\|\vv\|$ and $\|\nn_y\|\le43$. Bob's effects sum to $I$ at each setting. For either $x$,
\[
 \sum_a S_{a|x}=T=\frac1{86}\begin{pmatrix}51&2\\2&35\end{pmatrix}=HH^\dagger,\qquad
 H=\frac1{\sqrt{4386}}\begin{pmatrix}51&0\\2&\sqrt{1781}\end{pmatrix}.
\]
Since $H$ is invertible and $\tr T=1$, the following state is normalized and Alice's effects are positive and sum to $I$ for each $x$:
\[
 |\psi\rangle=(I\otimes H)(|00\rangle+|11\rangle),\qquad
 M_{a|x}=\big[H^{-1} S_{a|x}(H^{-1})^\dagger\big]^{\mathsf T}.
\]
The transpose is in the computational basis. With $M_{a|x}$ acting on Alice's qubit, the Born rule gives
\[
 p(a,b\mid x,y)=\langle\psi|M_{a|x}\otimes N_{b|y}|\psi\rangle.
\]
Expanding the state and using $\tr(\sigma_i\sigma_j)=2\delta_{ij}$ gives
\[
 p(a,b|x,y)=\tr(M_{a|x}^{\mathsf T}H^\dagger N_{b|y}H)
 =\tr(S_{a|x}N_{b|y})=\frac{43t+(2b-1)\vv\cdot\nn_y}{3698}.
\]

\textbf{Example.} For $x=y=0$ and $a=0$, we have $t=20$ and $\vv\cdot\nn_0=15\cdot43=645$. The two joint probabilities are
\[
 p(0,0\mid0,0)=\frac{860-645}{3698}=\frac{215}{3698},\qquad
 p(0,1\mid0,0)=\frac{860+645}{3698}=\frac{1505}{3698}.
\]
Their sum is $20/43$. The second numerator appears as $r_0$ in the first row of the next table. The common denominator is $3698=2\cdot43^2$.

\textbf{Symmetry.} Reversing the second Pauli component exchanges Alice's last two outcomes at $x=1$ and Bob's settings $1\leftrightarrow2$ and $3\leftrightarrow4$. The dot products, hence the probabilities, are unchanged under this simultaneous relabeling.
\newpage
\section*{3.\quad Why all five settings are necessary}
Use units of $1/D$ with $D=3698$. In a local model, let $U,V$ be Alice's answers at settings $0,1$, and $W_{ij}=D\Pr(U=i,V=j)$. This table describes hypothetical answers to both of Alice's settings in a local model. Only one is observed per run. Its row and column totals are
$R=(1720,946,1032)$ and $C=(1806,946,946)$. For Bob's answer $B_y$ define
$r_i=D\Pr(U=i,B_y=1)$, $c_j=D\Pr(V=j,B_y=1)$ and $s=\sum r_i=\sum c_j$.
The first six data columns follow from the Born formula.
\[
\begin{array}{c|rrr|rrr|rr}
 y&r_0&r_1&r_2&c_0&c_1&c_2&\min(W-L)&\min(H'-W)\\\hline
 0&1505&43&645&1333&430&430&0&60\\
 1&149&821&741&1149&120&442&84&0\\
 2&149&821&741&1149&442&120&84&0\\
 3&587&487&951&1681&39&305&98&0\\
 4&587&487&951&1681&305&39&98&0
\end{array}
\]
\textbf{Compatibility test.} For a nonnegative $W$ with these margins, a single setting $y$ is compatible with $W$ exactly when $L_{ij}\le W_{ij}\le H'_{ij}$ for every cell, where
\[
\begin{aligned}
 L_{ij}&=\max\{0,\ r_i+c_j-s,\ R_i-r_i+C_j-c_j-(D-s)\},\\
 H'_{ij}&=\min\{r_i+C_j-c_j,\ R_i-r_i+c_j\}.
\end{aligned}
\]
Indeed, the masses with $B_y=1$ must form a matrix $0\le F\le W$ with margins $r,c$. In the network from source to rows to columns to sink, give the three layers capacities $r,W,c$. By max-flow/min-cut a flow of value $s$ exists exactly when
\[
 r(A)-c(B)\le W(A,B^c)
\]
for all row and column subsets $A,B$, with sums over the indicated sets. Empty or full sets follow from the margins. Taking $A,B$ to be singletons or their complements gives precisely the four nontrivial bounds above. For multiple settings draw $(i,j)$ with probability $W_{ij}/D$, use their respective flows and sample Bob's bits independently conditional on $(i,j)$ with probabilities $F_{ij}/W_{ij}$, ignoring zero cells.

\textbf{Contradiction.} Setting 0 forces $W_{00}\ge645$. Assign settings 1 through 4 to the cells $(1,1)$, $(1,2)$, $(2,1)$ and $(2,2)$ in that order. Their upper bounds on these cells are $245,245,120,120$. Thus
\[
 W_{00}=R_0+C_0-D+\sum_{i,j>0}W_{ij}\le -172+730=558.
\]
\textbf{Bell inequality.} Write $r_i^{(y)},c_j^{(y)},s^{(y)}$ for the counts at setting $y$, and let $(y_{11},y_{12},y_{21},y_{22})=(1,2,3,4)$. Subtracting the lower bound from the upper bound gives the necessary condition for locality (cf.~\cite{z,p}).
\[
\frac{1}{D}\left[R_0+C_0-D+\sum_{i,j=1}^2\big(R_i-r_i^{(y_{ij})}+c_j^{(y_{ij})}\big)
 -\big(r_0^{(0)}+c_0^{(0)}-s^{(0)}\big)\right]\ge0 .
\]
The left side equals $(558-645)/3698=-87/3698$ for our correlations.

\textbf{Deleting one setting.} With $e_i$ the coordinate vectors indexed from zero, use
\[
 W^{(0)}=\begin{pmatrix}558&581&581\\456&245&245\\792&120&120\end{pmatrix},
\qquad W^{(y)}=W^{(0)}+87(e_i-e_0)(e_j-e_0)^{\mathsf T}
\]
when deleting 0 or the setting $y$ assigned to $(i,j)$, respectively. Deleting any of settings 1 through 4 frees its cell to exceed its former upper bound by 87. The update raises both that cell and $W_{00}$ by exactly the gap, preserving both margins. For example, deleting setting 1 allows $W_{11}$ to rise from 245 to 332. The compensating changes give
\[
 W^{(1)}=\begin{pmatrix}645&494&581\\369&332&245\\792&120&120\end{pmatrix}.
\]
The last two columns above give the minimum slacks over all cells and all four deletions retaining the indicated setting, by substitution. All are nonnegative. This proves locality after every deletion. Dimension one gives only product statistics, completing the proof.
\newpage
\section*{4.\quad Dimension and prior constructions}
\textbf{Projective measurements.} If Alice's two measurements on a qubit are projective, each has at most two nonzero outcomes. Removing impossible outcomes and relabeling gives binary measurements. The bound in \cite{z} then reduces to $2^2-2=2$. Any nonlocal behavior would already be nonlocal on at most two Bob settings, which survive some deletion. This excludes projective measurements on Alice's qubit for any state and any Bob dimension. Petkov's projective two-qutrit construction~\cite[Theorem~18(2)]{p} attains dimension three. Thus the minimum common local dimension is \textbf{two for general POVMs} and \textbf{three for projective measurements}.

\textbf{A comparison with the mixture construction.}
Constructions attaining the setting bound include those of Nistal \cite{n}, He \cite{he}, Yang and Qian \cite{q} and Petkov \cite{p}. Mixing a violating qubit experiment with local strategies can ensure locality after every deletion. The dimension of such a realization alone does not rule out a smaller realization of the same table. For the particular mixture of Yang and Qian \cite[Sections 2.1 and 2.3]{q}, a rank test does.

Flatten the probabilities into a matrix with rows $(x,a)$ and columns $(y,b)$. Its rank is at most $\min(d_A^2,d_B^2)$: on either side the entries pair conditional states with effects in the real vector space of Hermitian matrices. In \cite{q} put $A=3$, $X=B=2$ and take their mixture weight $1/(14A^X+1)=1/127$. For rows $(0,0),(0,1),(0,2),(1,1),(1,2)$ and columns $(11,0),(11,1),(12,1),(21,1),(*,1)$, where $11,12,21,22$ label the four settings paired with cells and $*$ labels the remaining setting, their formulas give the submatrix
\[
 P_5=\frac1{2540}\begin{pmatrix}
568&282&290&280&568\\142&708&710&280&142\\560&280&280&700&140\\
709&141&570&140&141\\280&560&140&560&140
\end{pmatrix},
\quad \det(2540P_5)=36\,358\,046\,256\,000 .
\]
Hence that particular table requires local dimension at least three on each side. For the mixing arguments of He, Brox, Nasser and Levin, see \cite[Section 4.4]{q2}.

\textbf{Discovery.} A numerical search enforcing locality on every four-setting restriction gave an initial Bell violation of $3/2048$. The symmetric example here gives $87/3698$. For each restriction, linear programming found a mixture of the $3^2\cdot 2^4=144$ possible deterministic strategies reproducing all 48 probabilities. We checked the weights exactly. Section~3 replaces those lists with one table and four updates.

\textbf{Verification.} The theorem \texttt{BellSettings.minimum\_dimension} (Lean 4.15.0 with Mathlib at tag v4.15.0) proves the minimum for general POVMs using explicit local mixtures. The projective corollary and rank comparison lie outside this proof. Python checks the operators, flows and determinant.

\textbf{AI assistance.} ChatGPT helped find both examples, simplify the locality proof, write code and draft the note. Claude checked the flows and determinant and reviewed an earlier Lean file without compiling it. It did not compare the matrix with~\cite{q}.

\end{document}